\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={The Interior Problem and the Union Problem for sets of uniqueness}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PF}{\mathrm{PF}}
\newcommand{\eps}{\varepsilon}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\suc}{succ}
\newlist{facts}{enumerate}{1}
\setlist[facts]{leftmargin=3.1em,labelwidth=2.4em,labelsep=0.6em,align=left,itemsep=3pt,topsep=4pt}

\begin{document}

\begin{center}
{\LARGE\bfseries The Interior Problem and the Union Problem\\[4pt] for sets of uniqueness}\\[11pt]
Peter Burton (pburton2@uwyo.edu) -- Claude Opus 5.6 written draft\\[3pt]
28 December 2026
\end{center}

\medskip
\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule}{\small This note was written by Claude Opus 5.6, an AI system made by Anthropic, under the direction of Peter Burton. The proofs were found by sessions of Claude on 27 and 28 December 2026. \textbf{No human has fully checked them.} Theorems~\ref{thm:A} and \ref{thm:B} have also been proved in Lean; the formal proofs are at \url{https://github.com/peterburton1728/sets-of-uniqueness}. Section~\ref{sec:prov} says how the proofs were found and checked.}}

\begin{quote}\small\textbf{Abstract.} A set $P\subseteq\R/2\pi\Z$ is a set of uniqueness if a trigonometric series that converges to $0$ at every point outside $P$ has only zero coefficients. We prove two theorems. (1) If every closed subset of $P$ is a set of uniqueness, then $P$ is a set of uniqueness; here $P$ is arbitrary. (2) The union of countably many Borel sets of uniqueness is a set of uniqueness. This gives positive answers to the Interior Problem and to the Union Problem, which go back to N.~K.~Bary and are Problems 3 and 1 in the list of Kechris and Louveau (1987). The proof of (1) rests on an estimate for formal products of a function that has an absolutely convergent Fourier series with a trigonometric series whose partial sums are bounded on a closed set. The proof of (2) combines (1) with an infinite game and Martin's theorem that Borel games are determined. Problems 2, 4, 5 and 17 of the same list are answered as well. The proofs of (1) and (2) are formalized in Lean~4; the answers to the other four problems are not.
\end{quote}

\section{Introduction}

\subsection{The theorems}
Let $\T=\R/2\pi\Z$. A trigonometric series $S\sim\sum_{n\in\Z}S(n)e^{inx}$ with complex coefficients has the symmetric partial sums $S_N(x)=\sum_{|n|\le N}S(n)e^{inx}$. A set $P\subseteq\T$ is a \emph{set of uniqueness} if the only series with $S_N(x)\to0$ for every $x\in\T\setminus P$ is $S=0$, the series whose coefficients are all $0$. Otherwise $P$ is a \emph{set of multiplicity}. Subsets of sets of uniqueness are sets of uniqueness.

\begin{maintheorem}[Interior Problem]\label{thm:A}
Let $P\subseteq\T$ be any set. If every closed subset of $P$ is a set of uniqueness, then $P$ is a set of uniqueness.
\end{maintheorem}

\begin{maintheorem}[Union Problem]\label{thm:B}
Let $E_1,E_2,\dots\subseteq\T$ be Borel sets of uniqueness. Then $\bigcup_nE_n$ is a set of uniqueness. More generally, $E'\cup\bigcup_nE_n$ is a set of uniqueness for every set of uniqueness $E'$, Borel or not.
\end{maintheorem}

Theorem~\ref{thm:B} becomes false if the word ``Borel'' is omitted: with the axiom of choice one can write $\T$ as the union of two sets that contain no uncountable closed set, and such sets are sets of uniqueness \cite[p.~46]{KL}.

\subsection{Background}
Both problems go back to the work of N.~K.~Bary in the 1920s \cite{Ba}. In the monograph of Kechris and Louveau they are discussed in Section~I.6, and they are Problems 3 and 1 of its list of open problems \cite[p.~349]{KL}. Both were open even for $G_\delta$ sets \cite[p.~4]{KL}, and negative answers were considered more likely \cite[pp.~47, 231 and 233]{KL}, \cite{KeS}. An article of Kholshchevnikova of 2019 still describes the Union Problem as open, for two $G_\delta$ sets and for a $G_\delta$ set and a countable set \cite[p.~67]{Kh2}. We know of no earlier solution. Searches of the web and of the arXiv on 27 and 28 December 2026 found none; they were not exhaustive.

Special cases of Theorem~\ref{thm:B} were known. Bary proved it in 1923 for closed sets. Kholshchevnikova \cite{Kh1} proved it for two sets of which one is both $G_\delta$ and $F_\sigma$, and for two disjoint $G_\delta$ sets; Carlet and Debs \cite{CD} proved it for countably many sets that are relatively closed in their union (see \cite[I.5]{KL}). Kechris and Louveau, and independently Debs and Saint Raymond, showed the following for $G_{\delta\sigma}$ sets $E_1,E_2,\dots$: if all closed subsets of each $E_n$ are sets of uniqueness, then all closed subsets of $\bigcup_nE_n$ are sets of uniqueness \cite[VII.1.4]{KL}. With Theorem~\ref{thm:A} this gives Theorem~\ref{thm:B} for $G_{\delta\sigma}$ sets at once. For Borel sets of higher class we use a game.

\subsection{The main steps}
Let $\PF$ be the Banach space of all trigonometric series $S$ with $S(n)\to0$ (\emph{pseudofunctions}), with the norm $\|S\|=\sup_n|S(n)|$. Let $A$ be the algebra of all functions on $\T$ with an absolutely convergent Fourier series. It acts on $\PF$ by formal multiplication, $(v,S)\mapsto v\cdot S$, and it is the dual space of $\PF$. The definitions, and the notion of support, are recalled in Section~\ref{sec:facts}. By a theorem of Piatetski-Shapiro and Kahane--Salem, a closed set is a set of multiplicity if and only if it supports a pseudofunction $S\ne0$ \cite[II.4.1]{KL}. Theorem~\ref{thm:A} is deduced from the following theorem.

\begin{maintheorem}[removability]\label{thm:C}
Let $S\in\PF$, let $F\subseteq\T$ be closed, and suppose that the partial sums $S_N$ are uniformly bounded on $F$ and that $S_N(x)\to0$ for almost every $x\in F$. If $v\in A$ and $v\cdot S$ is supported by $F$, then $v\cdot S=0$.
\end{maintheorem}

For smooth $v$ this is a consequence of Rajchman's theory of formal multiplication and a theorem of de la Vall\'ee-Poussin \cite[I.4.2 and I.5.3]{KL}. The point is that $v$ is an arbitrary element of $A$. In general a product $v\cdot S\ne0$ can be supported by a closed set on which $v$ vanishes; this is the failure of spectral synthesis \cite[p.~69]{KL}. Theorem~\ref{thm:C} says that it cannot happen on a set on which the partial sums of $S$ are bounded and tend to $0$. Theorem~\ref{thm:A} then follows by the shrinking method of \cite[VII.1]{KL}. For Theorem~\ref{thm:B} we need one more theorem.

\begin{maintheorem}[splitting]\label{thm:D}
Let $P\subseteq\T$ be closed, and let $E\subseteq\T$ be a Borel set that contains no closed set of multiplicity. If $S\in\PF$ is supported by $P$ and $\eps>0$, then there is $T\in\PF$ with $\|T-S\|\le\eps$ that is supported by a closed subset of $P\setminus E$.
\end{maintheorem}

\emph{The idea for Theorem~\ref{thm:C}.} Let $|S_N|\le M$ on $F$. The main point is the inequality
\begin{equation}\label{eq:Kintro}
|\pair uS|\le CM\int_\T|u(x)|\,dx\qquad\text{for all $u\in A$ such that $u\cdot S$ is supported by $F$},
\end{equation}
where $\pair uS$ is the constant term of $u\cdot S$ and $C$ is an absolute constant (Proposition~\ref{prop:K}). Theorem~\ref{thm:C} follows from it in a few lines. We prove \eqref{eq:Kintro} by cutting $\T$ into short intervals. For a short interval $I$ and a function $\varphi$ that vanishes outside $I$ and satisfies $|\varphi''|\le|I|^{-2}$ we construct $\Phi\in A$ that is equal to $\varphi$ near $F$ and satisfies $\|\Phi\cdot S\|\le CM|I|$ (Proposition~\ref{prop:window}). In \eqref{eq:Kintro} only the values near $F$ count, so $\Phi$ can take the place of $\varphi$.

If the partial sums at a point $y$ are bounded by $M$, then $S$ is odd about $y$ up to an error $O(M)$: the terms $S(n)e^{iny}+S(-n)e^{-iny}$ have bounded sums over all intervals of $n$. Let $y_0<y_1$ be the first and the last point of $F$ in $I$, and let $d=2(y_1-y_0)$. The translation by $d$ is the composition of the reflections in $y_0$ and in $y_1$. So near $I$, up to an error $O(M)$ in each frequency band of length $2\pi/d$, the series $S$ is a function with period $d$ that is odd about $y_0$,
\[\sum_{j\ge1}2iZ_j\sin\bigl(2\pi j(x-y_0)/d\bigr).\]
The numbers $Z_j$ can be large, and many of them can be large at the same time; we have no bound for them. But the partial sums are bounded at the other points of $F\cap I$ as well, and this gives $|Z_j\sin(2\pi j(y-y_0)/d)|\le CM$ for all $j$ and all $y\in F\cap I$. So $F\cap I$ lies in the set where all the large terms are $O(M)$ at the same time. Lemma~\ref{lem:mult} provides a function that is $1$ near this set, has a bounded norm in $A$, and is so small where the large terms are large that their sum, multiplied by it, has an integral of size $O(M|I|)$ over $I$. The bounds do not depend on the number of the large terms.

\emph{The idea for Theorem~\ref{thm:D}.} Two players choose a decreasing sequence of closed sets $D_k\subseteq P$ that shrinks to a point. Player~I plays functions $f_k\in A$. Player~II answers with a pseudofunction that is supported by the next set $D_{k+1}$ and is not annihilated by $f_k$. Player~I wants the point to lie in $E$, and player~II wants it to lie outside $E$. If player~II has a winning strategy, then $S$ is a limit of pseudofunctions supported by closed subsets of $P\setminus E$; for a function in $A$ that separated $S$ from the possible answers of player~II would be a legal move of player~I, and this move would have no answer. As $E$ is a Borel set, the game is determined, and it remains to see that player~I has no winning strategy. The moves of player~I are functions, so they can be multiplied by other functions. In this way a winning strategy of player~I would produce a pseudofunction $\ne0$ that is supported by a closed subset of $E$.

\emph{Where to begin.} For a first test of the proofs we suggest Lemma~\ref{lem:mult} and Proposition~\ref{prop:window} for Theorem~\ref{thm:A}, and Proposition~\ref{prop:Inot} for Theorem~\ref{thm:B}. The other parts use standard methods.

\section{Notation and facts}\label{sec:facts}

\paragraph{Functions.} Functions on $\T$ are identified with functions on $\R$ that have the period $2\pi$. We write $|E|$ for the Lebesgue measure of $E\subseteq\T$, so that $|\T|=2\pi$, $\diam E$ for the diameter with respect to the arc length, and $e_\xi(x)=e^{i\xi x}$ for $\xi\in\R$. $A$ is the algebra of all continuous functions $f$ on $\T$ with $\|f\|_A=\sum_n|\hat f(n)|<\infty$, where $\hat f(n)=\frac1{2\pi}\int_\T f(x)e^{-inx}\,dx$. It contains $C^\infty(\T)$. We have $\|fg\|_A\le\|f\|_A\|g\|_A$ and $\|e^f\|_A\le e^{\|f\|_A}$, and the substitution $x\mapsto mx$ with an integer $m\ne0$ does not change $\|f\|_A$.

\paragraph{Pseudofunctions.} $\PF$ is the Banach space of all trigonometric series $S$ with $S(n)\to0$ as $|n|\to\infty$, with the norm $\|S\|=\sup_n|S(n)|$. So $\PF=c_0(\Z)$. For $f\in A$ and $S\in\PF$ let
\[(f\cdot S)(n)=\sum_{k\in\Z}\hat f(k)S(n-k),\qquad\pair fS=(f\cdot S)(0)=\sum_{k\in\Z}\hat f(k)S(-k).\]
Then $f\cdot S\in\PF$, $\|f\cdot S\|\le\|f\|_A\|S\|$ and $f\cdot(g\cdot S)=(fg)\cdot S$. Hence
\begin{equation}\label{eq:pair}
\pair f{g\cdot S}=\pair{fg}S=\pair g{f\cdot S},\qquad(f\cdot S)(n)=\pair{e_{-n}f}S .
\end{equation}
In particular $\pair fS\ne0$ implies $f\cdot S\ne0$, and $S=0$ if $\pair fS=0$ for all $f\in A$.

\paragraph{Supports.} Let $F\subseteq\T$ be closed. A series $S\in\PF$ is \emph{supported by} $F$ if $\pair fS=0$ for every $f\in A$ that vanishes on a neighborhood of $F$. We write $\PF(F)$ for the set of these $S$. For an arbitrary set $X\subseteq\T$ let $\PF(X)$ be the union of the sets $\PF(F)$ over all closed $F\subseteq X$; for closed $X$ this is the same as before. We use the following properties, in which $F,F_k,K$ are closed sets.
\begin{facts}
\item[(S1)] $\PF(F)$ is a closed linear subspace of $\PF$, $\PF(\emptyset)=\{0\}$ and $\PF(\T)=\PF$. If $T\in\PF(F)$ and $f\in A$, then $f\cdot T\in\PF(F)$.
\item[(S2)] If $T\in\PF(F)$ and $f\in A$ vanishes outside $K$, then $f\cdot T\in\PF(F\cap K)$. For let $g\in A$ vanish on a neighborhood of $F\cap K$. Then $fg$ vanishes near every point of $F$: near the points of $K$ because of $g$, near the other points because of $f$. So $\pair g{f\cdot T}=\pair{fg}T=0$.
\item[(S3)] If $T\in\PF(F)$ and $h\in A$ is $1$ on a neighborhood of $F$, then $h\cdot T=T$, because $(1-h)e_{-n}$ vanishes on this neighborhood for every $n$.
\item[(S4)] If $F_0\supseteq F_1\supseteq\cdots$, $T_k\in\PF(F_k)$ and $T_k\to T$ in $\PF$, then $T\in\PF(\bigcap_kF_k)$. For if $f\in A$ vanishes on an open set $U\supseteq\bigcap_kF_k$, then $F_k\subseteq U$ for all large $k$ by compactness, so $\pair f{T_k}=0$ for these $k$, and $\pair fT=0$.
\item[(S5)] If $T\in\PF$, $T\ne0$ and $\delta>0$, then there are a closed set $K$ with $\diam K\le\delta$ and a function $\phi\in A$ that vanishes outside $K$ with $\pair\phi T\ne0$. For there is $n$ with $\pair{e_{-n}}T=T(n)\ne0$, and we can take $\phi=\chi e_{-n}$, where $\chi$ is a suitable member of a finite smooth partition of unity on $\T$ whose members vanish outside closed arcs of length $\le\delta$.
\end{facts}

\paragraph{Known theorems.} We use the following facts.
\begin{facts}
\item[(F1)] (Hahn--Banach) The dual space of $\PF$ is $A$, with the pairing $\pair fS$. So if $V$ is a linear subspace of $\PF$ and $T\in\PF$ does not lie in the closure of $V$, then there is $f\in A$ with $\pair fT\ne0$ and $\pair fR=0$ for all $R\in V$.
\item[(F2)] (Cantor--Lebesgue \cite[I.3.6]{KL}) If $S_N(x)\to0$ for all $x$ in a set of positive measure, then $S\in\PF$.
\item[(F3)] (Rajchman \cite[I.4.2]{KL}) If $S\in\PF$ and $\varphi\in C^\infty(\T)$, then $(\varphi\cdot S)_N(x)-\varphi(x)S_N(x)\to0$ for every $x\in\T$.
\item[(F4)] (localization \cite[II.3.5]{KL}) If $F$ is closed and $T\in\PF(F)$, then $T_N(x)\to0$ for every $x\in\T\setminus F$. This follows from (F3): choose $\varphi\in C^\infty(\T)$ with $\varphi=1$ on a neighborhood of $F$ and $\varphi(x)=0$; then $\varphi\cdot T=T$ by (S3).
\item[(F5)] (Wiener \cite[II.2.3]{KL}) If $v\in A$ and $v(x_0)\ne0$, then there is $w\in A$ with $vw=1$ on a neighborhood of $x_0$. (Apply the theorem that $1/g\in A$ if $g\in A$ has no zeros to $g=v(x_0)+\chi\,(v-v(x_0))$ with a suitable smooth cut-off function $\chi$.)
\item[(F6)] (Martin \cite{Ma2}, \cite[20.5]{Ke}) Let $\mathcal T$ be a nonempty pruned tree of finite sequences from an arbitrary set, and let $W$ be a Borel set in the space $[\mathcal T]$ of its infinite branches, with the topology that comes from the discrete topology on the set. Two players extend a sequence in $\mathcal T$ alternately, and the first player wins if the resulting branch lies in $W$. Then one of the two players has a winning strategy.
\end{facts}

$C$ denotes absolute constants $\ge1$, which may change from line to line. $C_1,C_2,\dots$ are fixed absolute constants.

\section{Two lemmas}\label{sec:tools}

Let $f\in C^2(\R)$ vanish outside an interval of length $\ell$, and let $|f|\le B$ and $|f''|\le B\ell^{-2}$. Then
\begin{equation}\label{eq:decay}
\Bigl|\int_\R f(x)e^{i\kappa x}\,dx\Bigr|\le4B\ell\,(1+\ell|\kappa|)^{-2}\qquad(\kappa\in\R),
\end{equation}
because the left side is at most $B\ell$ and, by two integrations by parts, at most $\kappa^{-2}\int|f''|\le B\ell\,(\ell\kappa)^{-2}$. If $\ell\le5$, we also write $fe_\kappa$ for the function on $\T$ that is $f(x)e^{i\kappa x}$ on this interval and $0$ on the rest of the period; here $\kappa$ is any real number. By \eqref{eq:decay}
\begin{equation}\label{eq:bump}
\|fe_\kappa\|_A\le\sum_{n\in\Z}4B\ell\,(1+\ell|n-\kappa|)^{-2}\le CB .
\end{equation}

\begin{lemma}[a multiplier]\label{lem:mult}
There is an absolute constant $C_1$ with the following property. Let $J$ be a finite set of positive integers, and let $0<\alpha_j\le\frac1{10}$ for $j\in J$. Then there is $\Theta\in A$ such that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\Theta=1$ on the open set $\{z\in\T:|\sin jz|<2\alpha_j\text{ for all }j\in J\}$;
\item $\|\Theta\|_A\le C_1$;
\item $\displaystyle\int_\T|\Theta(z)|\sum_{j\in J}\frac{|\sin jz|}{\alpha_j}\,dz\le C_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $J=\emptyset$, let $\Theta=1$. Otherwise let $N\ge1$ be the number of elements of $J$. Fix a real function $p\in C^\infty(\T)$ with $\int_\T p\,dz=0$ and with $p(z)=1$ whenever $|\sin z|\le\frac15$. Fix an even function $\eta\in C^\infty(\R)$ with $0\le\eta\le1$, $\eta=1$ on $[-2,2]$ and $\eta=0$ outside $[-3,3]$, and for $0<\alpha\le\frac1{10}$ let
\[g_\alpha(z)=\Bigl(\frac{\sin z}\alpha\Bigr)^2\,\eta\Bigl(\frac{\sin z}\alpha\Bigr).\]
This function vanishes unless $|\sin z|<3\alpha$, that is, outside two arcs of length $\le7\alpha$ about $0$ and $\pi$. Moreover $0\le g_\alpha\le9$ and $|g_\alpha''|\le C\alpha^{-2}$. So $\|g_\alpha\|_A\le C_2$ by \eqref{eq:bump}. Let
\[Q(z)=\frac1N\sum_{j\in J}\frac{\sin^2jz}{\alpha_j^2},\qquad\widetilde Q(z)=\frac1N\sum_{j\in J}g_{\alpha_j}(jz),\qquad P(z)=\frac1N\sum_{j\in J}p(jz),\qquad\Theta=e^{\widetilde Q-Q}P^2 .\]
Since the substitutions $z\mapsto jz$ do not change the norm of $A$, we have $\|\widetilde Q\|_A\le C_2$ and $\|P\|_A\le\|p\|_A$.

(i) Let $|\sin jz|<2\alpha_j$ for all $j\in J$. Then $|\sin jz|<\frac15$, hence $g_{\alpha_j}(jz)=\alpha_j^{-2}\sin^2jz$ and $p(jz)=1$ for all $j\in J$. So $\widetilde Q(z)=Q(z)$, $P(z)=1$ and $\Theta(z)=1$.

(ii) Let $c_j=1/(2N\alpha_j^2)$. Then $-Q(z)=\sum_{j\in J}c_j\cos2jz-\sum_{j\in J}c_j$, and $\|\cos2jz\|_A=1$. Hence $\|e^{-Q}\|_A\le e^{\sum c_j}\,e^{-\sum c_j}=1$, however small the numbers $\alpha_j$ are. So $\|\Theta\|_A\le e^{C_2}\|p\|_A^2$.

(iii) We have $\hat P(0)=0$. For $n\ne0$ the coefficient $\hat P(n)$ is $\frac1N\sum\hat p(n/j)$, where the sum is over all $j\in J$ that divide $n$; the numbers $n/j$ are different for different $j$. So $|\hat P(n)|\le\frac1N\|p\|_A$ for all $n$, and
\[\int_\T|P|^2\,dz=2\pi\sum_n|\hat P(n)|^2\le2\pi\cdot\frac{\|p\|_A}N\cdot\|P\|_A\le\frac{2\pi}N\|p\|_A^2 .\]
We have $|\Theta|\le e^9e^{-Q}|P|^2$, because $0\le\widetilde Q\le9$. The sum in (iii) is at most $N\sqrt{Q(z)}$ by the Cauchy--Schwarz inequality, and $\sqrt Q\,e^{-Q}\le1$. So the integral in (iii) is at most $e^9N\int_\T|P|^2\,dz\le2\pi e^9\|p\|_A^2$.
\end{proof}

\begin{lemma}[Abel summation]\label{lem:abel}
Let $S$ be a trigonometric series and $M\ge0$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $|S_N(y)|\le M$ for all $N\ge0$, and let the numbers $\theta(1),\theta(2),\dots$ be $0$ from some index on. Then
\[\Bigl|\sum_{n\ge1}\theta(n)\bigl(S(n)e^{iny}+S(-n)e^{-iny}\bigr)\Bigr|\le2M\sum_{n\ge1}|\theta(n)-\theta(n+1)| .\]
\item Let $y_0<y_1$ be real numbers with $|S_N(y_0)|\le M$ and $|S_N(y_1)|\le M$ for all $N\ge0$, and let $d=2(y_1-y_0)$. Let $\theta(n)$, $n\in\Z$, be numbers of which only finitely many are not $0$. Then
\[\Bigl|\sum_{n\in\Z}\theta(n)\,(e^{ind}-1)\,S(n)e^{iny_0}\Bigr|\le4M\sum_{n\in\Z}\bigl(|\theta(n)-\theta(n+1)|+d\,|\theta(n)|\bigr).\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The $n$-th bracket is $S_n(y)-S_{n-1}(y)$. So the sum is $-\theta(1)S_0(y)+\sum_{n\ge1}(\theta(n)-\theta(n+1))S_n(y)$, and $|\theta(1)|\le\sum_{n\ge1}|\theta(n)-\theta(n+1)|$.

(ii) Let $a=d/2=y_1-y_0$. Since $e^{ina}e^{iny_1}=e^{in(y_0+d)}$ and $e^{ina}e^{-iny_1}=e^{-iny_0}$, the terms with $S(-n)$ cancel in
\begin{multline*}
\sum_{n\ge1}\theta(n)e^{ina}\bigl(S(n)e^{iny_1}+S(-n)e^{-iny_1}\bigr)-\sum_{n\ge1}\theta(n)\bigl(S(n)e^{iny_0}+S(-n)e^{-iny_0}\bigr)\\
=\sum_{n\ge1}\theta(n)\,(e^{ind}-1)\,S(n)e^{iny_0}.
\end{multline*}
We apply (i) to both sums. As $|\theta(n)e^{ina}-\theta(n+1)e^{i(n+1)a}|\le|\theta(n)-\theta(n+1)|+a|\theta(n+1)|$, the right side is at most $2M\sum_{n\ge1}\bigl(2|\theta(n)-\theta(n+1)|+a|\theta(n+1)|\bigr)$ in modulus. The terms with $n\le-1$ are treated in the same way, with $\theta(-n)$ and $e^{-ina}$ in place of $\theta(n)$ and $e^{ina}$, and the term with $n=0$ is $0$.
\end{proof}

Part (i) says that $S$ is almost odd about every point at which its partial sums are bounded. Part (ii) says that $S$ is almost invariant under the translation by $d$.

\section{The estimate for one interval}\label{sec:window}

\begin{proposition}\label{prop:window}
There is an absolute constant $C_3$ with the following property. Let $S\in\PF$, let $F\subseteq\T$ be closed, let $0<M<\infty$, and suppose that $|S_N(x)|\le M$ for all $N\ge0$ and all $x\in F$. Let $I$ be a closed interval of length $|I|\le1$, and let $\varphi\in C^2(\T)$ vanish outside $I$ and satisfy $|\varphi''|\le|I|^{-2}$. Then there is $\Phi\in A$ such that $\Phi=\varphi$ on a neighborhood of $F$, $\Phi=0$ outside $I$, and
\[\|\Phi\cdot S\|\le C_3\,M\,|I| .\]
\end{proposition}

\begin{proof}
As $\varphi$ vanishes outside $I$, the bound for $\varphi''$ gives $|\varphi^{(\nu)}|\le|I|^{-\nu}$ for $\nu=0,1,2$. We regard $I$ as an interval in $\R$ and $F\cap I$ as a compact subset of $\R$.

If $F\cap I=\emptyset$, let $\Phi=0$. If $F\cap I$ consists of one point $y_0$, fix $\psi_0\in C^2(\R)$ that is $1$ near $0$ and vanishes outside $[-1,1]$, and let $\Phi(x)=\varphi(x)\psi_0((x-y_0)/\eps)$ with $0<\eps\le|I|$. By \eqref{eq:decay}, $|(\Phi\cdot S)(k)|\le C\sum_n\eps(1+\eps|n|)^{-2}|S(k-n)|$. Since $S(n)\to0$, this tends to $0$ as $\eps\to0$, uniformly in $k$; so $\|\Phi\cdot S\|\le M|I|$ if $\eps$ is small.

Now suppose that $F\cap I$ has at least two points. Let $y_0<y_1$ be its smallest and its largest point, and let
\[d=2(y_1-y_0)\le2|I|,\qquad u=x-y_0,\qquad\gamma_j=2\pi j/d\quad(j\in\Z).\]

\emph{Step 1: frequency bands of length $2\pi/d$.} For $j\in\Z$ let $B_j$ be the set of all $n\in\Z$ for which $j$ is the integer nearest to $nd/2\pi$; if two integers are equally near, we take the one with the larger absolute value. Then $B_{-j}=-B_j$, the elements of $B_j$ are consecutive integers, $|n-\gamma_j|\le\pi/d$ for $n\in B_j$, and $B_j$ has at most $2\pi/d+1$ elements. Let
\[W_j(x)=\sum_{n\in B_j}S(n)e^{inx},\qquad b_j(x)=e^{-i\gamma_ju}W_j(x),\qquad Z_j=b_j(y_0)=W_j(y_0).\]
We claim that there is an absolute constant $C_4$ with
\begin{align}
&|b_j'(x)|\le C_4M/d,\quad|b_j''(x)|\le C_4M/d^2,\quad|b_j(x)-Z_j|\le C_4M&&(j\in\Z,\ |u|\le d),\label{eq:cell}\\
&|Z_0|\le M,\qquad|Z_j+Z_{-j}|\le2M&&(j\ge1),\label{eq:odd}\\
&|Z_j|\,|\sin\gamma_j(y-y_0)|\le C_5M,\qquad C_5=C_4+2&&(j\ge1,\ y\in F\cap I).\label{eq:zero}
\end{align}

\emph{Proof of \eqref{eq:cell}.} Let $\nu\in\{1,2\}$. Since $e^{i\gamma_jd}=1$, we have
\[b_j^{(\nu)}(x)=\sum_{n\in B_j}\bigl(i(n-\gamma_j)\bigr)^\nu e^{i(n-\gamma_j)u}S(n)e^{iny_0}=\sum_{n\in\Z}\theta(n)\,(e^{ind}-1)\,S(n)e^{iny_0},\]
where $\theta(n)=0$ for $n\notin B_j$ and
\[\theta(n)=d^{-\nu}\mu\bigl((n-\gamma_j)d\bigr)\quad(n\in B_j),\qquad\mu(t)=\frac{(it)^\nu}{e^{it}-1}\,e^{itu/d}\quad(|t|\le\pi).\]
The denominator has only the zero $t=0$ in $[-\pi,\pi]$, and it is canceled by the numerator. So $\mu$ is a $C^1$ function with $|\mu|+|\mu'|\le C$ for $|u|\le d$. When $n$ runs through $B_j$, the argument $t=(n-\gamma_j)d$ grows by $d$ at each step; so consecutive values of $\theta$ differ by at most $Cd^{-\nu}d$. At the two ends of $B_j$ the sequence $\theta$ jumps by at most $Cd^{-\nu}$. Since $B_j$ has at most $2\pi/d+1$ elements and $d\le2$,
\[\sum_{n\in\Z}\bigl(|\theta(n)-\theta(n+1)|+d\,|\theta(n)|\bigr)\le Cd^{-\nu}.\]
Lemma~\ref{lem:abel}(ii) gives the first two estimates in \eqref{eq:cell}, and the third one follows from the first.

\emph{Proof of \eqref{eq:odd} and \eqref{eq:zero}.} We have $B_0=\{n:|n|<\pi/d\}$. So $W_0$ is a partial sum of $S$, and $|Z_0|=|W_0(y_0)|\le M$. For $j\ge1$ we have $B_j\cup B_{-j}=\{n:(2j-1)\pi/d\le|n|<(2j+1)\pi/d\}$. So $W_j+W_{-j}$ is the difference of two partial sums of $S$, and
\[|W_j(y)+W_{-j}(y)|\le2M\qquad(j\ge1,\ y\in F).\]
For $y=y_0$ this is the second part of \eqref{eq:odd}. Let $y\in F\cap I$ and $\omega=\gamma_j(y-y_0)$. Then $0\le y-y_0\le d/2$, and $W_{\pm j}(y)=e^{\pm i\omega}b_{\pm j}(y)$. By \eqref{eq:cell} we get $|e^{i\omega}Z_j+e^{-i\omega}Z_{-j}|\le2M+2C_4M$. By \eqref{eq:odd} we may replace $Z_{-j}$ by $-Z_j$ here if we add $2M$ on the right side. So $2|Z_j|\,|\sin\omega|\le(4+2C_4)M$.

\emph{Step 2: the large bands.} Let
\[J=\{j\ge1:|Z_j|\ge10\,C_5M\},\qquad\alpha_j=\frac{C_5M}{|Z_j|}\in\bigl(0,\tfrac1{10}\bigr]\quad(j\in J).\]
The set $J$ is finite, because $S(n)\to0$ and the number of elements of $B_j$ is bounded for fixed $d$. We have no bound for the number of elements of $J$, nor for the numbers $|Z_j|$. But by \eqref{eq:zero}
\begin{equation}\label{eq:F}
|\sin\gamma_j(y-y_0)|\le\alpha_j\qquad(j\in J,\ y\in F\cap I).
\end{equation}
Let $\Theta$ be the function of Lemma~\ref{lem:mult} for $J$ and $(\alpha_j)_{j\in J}$, and let $\Theta_I(x)=\Theta(2\pi u/d)$. This is a function on $\R$ with the period $d$. Since $\gamma_ju=j\cdot2\pi u/d$, it follows from \eqref{eq:F} and Lemma~\ref{lem:mult}(i) that $\Theta_I=1$ on a neighborhood of $F\cap I$.

We split off the large part of $S$. Let $G(x)=\sum_{j\in J}2iZ_j\sin\gamma_ju$, and let
\[E_j=W_j-Z_je^{i\gamma_ju},\quad E_{-j}=W_{-j}+Z_je^{-i\gamma_ju}\quad(j\in J),\qquad E_j=W_j\quad\text{for all other }j\in\Z .\]
Then $\sum_{j\in J}(W_j+W_{-j})=G+\sum_{j\in J}(E_j+E_{-j})$. By \eqref{eq:cell}, \eqref{eq:odd} and the definition of $J$,
\begin{equation}\label{eq:rest}
E_j(x)=e^{i\gamma_ju}r_j(x)\quad\text{with}\quad|r_j^{(\nu)}(x)|\le CMd^{-\nu}\qquad(j\in\Z,\ |u|\le d,\ \nu=0,1,2).
\end{equation}
For if $j\in J$, then $r_j=b_j-Z_j$ and $r_{-j}=(b_{-j}-Z_{-j})+(Z_j+Z_{-j})$. For the other $j$ we have $r_j=b_j$ and $|Z_j|\le(10C_5+2)M$.

\emph{Step 3: the function $\Phi$.} Choose $\psi\in C^2(\R)$ with $\psi=1$ on a neighborhood of $[y_0,y_1]$, $\psi=0$ outside $[y_0-\frac d2,y_0+d]$, and $|\psi^{(\nu)}|\le Cd^{-\nu}$ for $\nu\le2$. This is possible because $y_1=y_0+\frac d2$. We regard $\varphi$ as a function on $\R$ that vanishes outside $I$, and put
\[f=\varphi\,\psi,\qquad\Phi=f\,\Theta_I=\varphi\,\psi\,\Theta_I .\]
Since $|\varphi^{(\nu)}|\le|I|^{-\nu}\le(2/d)^\nu$, we have $|f^{(\nu)}|\le Cd^{-\nu}$ for $\nu\le2$. Moreover $f$ vanishes outside an interval of length $\frac32d\le3$ on which $|u|\le d$. Let $\Theta(z)=\sum_lc_le^{ilz}$ with $\sum_l|c_l|\le C_1$. Then $\Phi=\sum_lc_l\,f\,e^{i\gamma_lu}$, and by \eqref{eq:bump} this defines an element of $A$. Clearly $\Phi=0$ outside $I$. We also have $\Phi=\varphi$ on a neighborhood of $F$: near $F\cap I$ we have $\psi\,\Theta_I=1$, and the rest of $F$ lies in the open set $\T\setminus I$, where $\Phi=\varphi=0$.

\emph{Step 4: the bound.} Let $k\in\Z$. In the following integrals $\Phi=f\,\Theta_I$ is regarded as a function on $\R$ with compact support. Since $\sum_n|\hat\Phi(n)|<\infty$ and $S$ is bounded, we may sum over the bands and get
\[2\pi(\Phi\cdot S)(k)=\sum_{n\in\Z}S(n)\int_\R\Phi\,e_{n-k}\,dx=\sum_{j\in\Z}\int_\R\Phi\,e_{-k}W_j\,dx=\int_\R\Phi\,e_{-k}\,G\,dx+\sum_{j\in\Z}\int_\R\Phi\,e_{-k}E_j\,dx .\]
\emph{The large part.} We have $|G|\le2\sum_{j\in J}|Z_j|\,|\sin\gamma_ju|=2C_5M\sum_{j\in J}|\sin(j\cdot2\pi u/d)|/\alpha_j$. The function $f$ is bounded by $C$, and it vanishes outside an interval that is shorter than two periods of $\Theta_I$. With $z=2\pi u/d$, Lemma~\ref{lem:mult}(iii) gives
\[\Bigl|\int_\R\Phi\,e_{-k}\,G\,dx\Bigr|\le CM\cdot2\cdot\frac d{2\pi}\int_\T|\Theta(z)|\sum_{j\in J}\frac{|\sin jz|}{\alpha_j}\,dz\le CMd .\]
\emph{The rest.} By \eqref{eq:rest}, $\bigl|\int_\R\Phi\,e_{-k}E_j\,dx\bigr|\le\sum_l|c_l|\,\bigl|\int_\R fr_j\,e^{i(\gamma_l+\gamma_j-k)x}\,dx\bigr|$. The function $fr_j$ vanishes outside an interval of length $\frac32d$; it is bounded by $CM$, and its second derivative by $CMd^{-2}$. So \eqref{eq:decay} and $\gamma_jd=2\pi j$ give
\[\sum_{j\in\Z}\Bigl|\int_\R\Phi\,e_{-k}E_j\,dx\Bigr|\le\sum_l|c_l|\sum_{j\in\Z}\frac{CMd}{(1+|2\pi j+2\pi l-kd|)^2}\le CMd .\]
Together $|(\Phi\cdot S)(k)|\le CMd\le CM|I|$ for every $k\in\Z$.
\end{proof}

\section{Removability: proof of Theorem \ref{thm:C}}\label{sec:remov}

\begin{proposition}\label{prop:K}
There is an absolute constant $C_6$ with the following property. Let $S\in\PF$, let $F\subseteq\T$ be closed, and let $|S_N(x)|\le M$ for all $N\ge0$ and $x\in F$. If $u\in A$ and $u\cdot S\in\PF(F)$, then
\begin{equation}\label{eq:K}
|\pair uS|\le C_6\,M\int_\T|u(x)|\,dx .
\end{equation}
\end{proposition}

\begin{proof}
We may assume that $M>0$, since $M$ can be replaced by any larger number. Fix nonnegative $\beta,\beta^+\in C^\infty(\R)$ such that $\beta=0$ outside $[-1,1]$, $\sum_{k\in\Z}\beta(x-k)=1$ for all $x$, $\beta^+=1$ on $[-1,1]$ and $\beta^+=0$ outside $[-2,2]$. Let $m\ge13$ be an integer, and let $\rho=2\pi/m<\frac12$. For $1\le k\le m$ let $x_k=k\rho$, $I_k=[x_k-\rho,x_k+\rho]$, $\varphi_k(x)=\beta((x-x_k)/\rho)$ and $\chi_k(x)=\beta^+((x-x_k)/\rho)$, regarded as functions on $\T$. Then $\sum_k\varphi_k=1$. We have $|I_k|=2\rho<1$ and $|\varphi_k''|\le C\rho^{-2}$. So Proposition~\ref{prop:window}, applied to $c\,\varphi_k$ with a small absolute constant $c>0$, gives after division by $c$ functions $\Phi_k\in A$ with
\[\Phi_k=\varphi_k\text{ on a neighborhood of }F,\qquad\Phi_k=0\text{ outside }I_k,\qquad\|\Phi_k\cdot S\|\le CM\rho .\]
Now $\sum_k\Phi_k=1$ on a neighborhood of $F$. So $u\cdot S=\sum_k\Phi_k\cdot(u\cdot S)$ by (S3), and by \eqref{eq:pair}
\[\pair uS=\sum_{k=1}^m\pair{u\Phi_k}S .\]
Since $\chi_k=1$ on $I_k$, we have $u\Phi_k=(u(x_k)+q_k)\Phi_k$ with $q_k=\chi_k\cdot(u-u(x_k))$, and therefore
\begin{equation}\label{eq:oneterm}
|\pair{u\Phi_k}S|=|\pair{u(x_k)+q_k}{\Phi_k\cdot S}|\le CM\rho\,\bigl(|u(x_k)|+\|q_k\|_A\bigr).
\end{equation}

We claim that $\|q_k\|_A\le C\omega(\rho)$ with $\omega(\rho)=\sum_n|\hat u(n)|\min(1,|n|\rho)$. For this it suffices that $\|\chi_k\cdot(e_n-e_n(x_k))\|_A\le C\min(1,|n|\rho)$. If $|n|\rho\ge1$, the left side is at most $2\|\chi_k\|_A\le C$ by \eqref{eq:bump}. If $|n|\rho<1$, the function $\chi_k\cdot(e_n-e_n(x_k))$ vanishes outside an interval of length $4\rho$. It is bounded by $C|n|\rho$, and its second derivative by $C(\rho^{-2}|n|\rho+\rho^{-1}|n|+n^2)\le C|n|\rho\cdot\rho^{-2}$. So the claim follows from \eqref{eq:bump}.

We sum \eqref{eq:oneterm} over $k$ and get
\[|\pair uS|\le CM\sum_{k=1}^m\rho\,|u(x_k)|+CM\,\omega(2\pi/m).\]
For $m\to\infty$ the first sum tends to $\int_\T|u|\,dx$, because $u$ is continuous, and $\omega(2\pi/m)\to0$ by dominated convergence.
\end{proof}

\begin{remark}\label{rem:R}
The inequality \eqref{eq:K} means that $S$ has a bounded restriction to $F$. The set of all $u\in A$ with $u\cdot S\in\PF(F)$ is an ideal of $A$, and by \eqref{eq:K} the functional $u\mapsto\pair uS$ on it is bounded for the norm of $L^1(\T)$. By the Hahn--Banach theorem there is a measurable function $R$ with $|R|\le C_6M$ and $\pair uS=\int_\T uR\,dx$ for all these $u$. If $v\cdot S\in\PF(F)$, then $(v\cdot S)(n)=\pair{e_{-n}v}S=\int_\T e^{-inx}v(x)R(x)\,dx$ for all $n$. So $v\cdot S$ is the Fourier series of the bounded function $2\pi vR$. This remark is not used below.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $|S_N|\le M$ on $F$ for all $N$, let $v\in A$, and suppose that $V=v\cdot S\in\PF(F)$. Let $D=C_6M$.

\emph{Step 1. If $\varphi\in C^\infty(\T)$, $w\in A$ and $\varphi wv=\varphi$, then $\varphi\cdot S=0$.} The series $T=\varphi\cdot S=(\varphi w)\cdot V$ is supported by $F$. For $g\in A$ the series $(g\varphi)\cdot S=g\cdot T$ is supported by $F$, too, and Proposition~\ref{prop:K} gives
\[|\pair gT|=|\pair{g\varphi}S|\le D\int_\T|g\varphi|\,dx\le D'\int_\T|g|\,dx,\qquad D'=D\max|\varphi| .\]
Take $g=\sum_{|n|\le N}\overline{T(-n)}\,e_n$, and let $\sigma=\sum_{|n|\le N}|T(n)|^2$. Then $\pair gT=\sigma$, and $\int_\T|g|\,dx\le\sqrt{2\pi}\,\bigl(\int_\T|g|^2\,dx\bigr)^{1/2}=2\pi\sqrt\sigma$. So $\sigma\le2\pi D'\sqrt\sigma$, that is, $\sigma\le(2\pi D')^2$ for every $N$. Hence $T$ is the Fourier series of a function in $L^2(\T)$. The partial sums $T_N$ converge to it in $L^2(\T)$, and a subsequence converges to it almost everywhere. On the other hand $T_N(x)\to0$ for almost every $x$: for almost every $x\in F$ this follows from (F3) and $S_N(x)\to0$, and for $x\notin F$ it follows from (F4). So the function is $0$ almost everywhere, and $T=0$.

\emph{Step 2. $V=0$.} Let $\eps>0$. If $v(x_0)\ne0$, then by (F5) there are $w\in A$ and an open set $O\ni x_0$ with $wv=1$ on $O$. If $\varphi\in C^\infty(\T)$ vanishes outside $O$, then $\varphi wv=\varphi$, hence $\varphi\cdot V=v\cdot(\varphi\cdot S)=0$ by Step~1. Finitely many of these sets $O$ cover the compact set $\{|v|\ge\eps\}$. So with a smooth partition of unity we obtain $\chi\in C^\infty(\T)$ with $0\le\chi\le1$, $\chi=1$ on $\{|v|\ge\eps\}$, and $\chi\cdot V=0$. Let $g\in A$. Then
\[\pair gV=\pair g{(1-\chi)\cdot V}=\pair{g(1-\chi)v}S,\]
and $(g(1-\chi)v)\cdot S=(g(1-\chi))\cdot V$ is supported by $F$. By Proposition~\ref{prop:K}
\[|\pair gV|\le D\int_\T|g|\,(1-\chi)\,|v|\,dx\le D\eps\int_\T|g|\,dx,\]
because $1-\chi=0$ where $|v|\ge\eps$. As $\eps>0$ was arbitrary, $\pair gV=0$ for all $g\in A$, and $V=0$.
\end{proof}

\begin{remark}
It is essential that \emph{all} partial sums are bounded on $F$. Kozma and Olevskii \cite{KO} constructed a series $S\ne0$ in $\PF$ and a sequence $N_1<N_2<\cdots$ with $S_{N_k}(x)\to0$ for every $x$. Let $F_0$ be the support of $S$, the smallest closed set that supports $S$. It is the union of the closed sets $\{x\in F_0:|S_{N_k}(x)|\le m\text{ for all }k\}$, $m\ge1$. By Baire's theorem one of these sets contains $F_0\cap V$ for some open set $V$ that meets $F_0$. So there is $\varphi\in C^\infty(\T)$ that vanishes outside a closed subset of $V$, such that $\varphi\cdot S\ne0$, and $\varphi\cdot S$ is supported by a closed set $F\subseteq F_0\cap V$ on which the sums $S_{N_k}$ are uniformly bounded. Hence Theorem~\ref{thm:C} becomes false if its hypotheses are required only for a subsequence of the partial sums. In our proof all partial sums are needed in Lemma~\ref{lem:abel} and for \eqref{eq:odd} and \eqref{eq:zero}.
\end{remark}

\section{The Interior Problem: proof of Theorem \ref{thm:A}}\label{sec:interior}

The next lemma is the shrinking method of \cite[VII.1.2 and VII.1.3]{KL}. There the sets $K_j$ are closed sets of uniqueness.

\begin{lemma}\label{lem:push}
Let $S\in\PF$, and let $K_1,K_2,\dots\subseteq\T$ be closed sets with the following property: if $v\in A$ and $v\cdot S\in\PF(K_j)$ for some $j$, then $v\cdot S=0$. Then for every $\eps>0$ there is $T\in\PF(\T\setminus\bigcup_jK_j)$ with $\|T-S\|\le\eps$.
\end{lemma}

\begin{proof}
(a) \emph{Let $v\in A$, $R=v\cdot S$, $j\ge1$ and $\eta>0$. Then there is $h\in A$ that vanishes on a neighborhood of $K_j$ and satisfies $\|h\cdot R-R\|<\eta$.} Suppose not. The series $h\cdot R$, where $h\in A$ vanishes on a neighborhood of $K_j$, form a linear subspace of $\PF$, and $R$ does not lie in its closure. By (F1) there is $a\in A$ with $\pair aR\ne0$ and $\pair a{h\cdot R}=0$ for all these $h$. By \eqref{eq:pair}, $\pair a{h\cdot R}=\pair h{(av)\cdot S}$. So $(av)\cdot S\in\PF(K_j)$, and by hypothesis $(av)\cdot S=0$. Hence $\pair aR=((av)\cdot S)(0)=0$, a contradiction.

(b) Let $T_0=S$. By (a) we can choose successively functions $h_j\in A$ that vanish on open sets $O_j\supseteq K_j$ such that $T_j=h_j\cdot T_{j-1}$ satisfies $\|T_j-T_{j-1}\|\le\eps2^{-j}$; note that $T_{j-1}=(h_{j-1}\cdots h_1)\cdot S$. The sequence $T_j$ converges to some $T\in\PF$ with $\|T-S\|\le\eps$. By (S2), $T_j\in\PF(F_j)$ with $F_j=\T\setminus(O_1\cup\dots\cup O_j)$. By (S4), $T\in\PF(\bigcap_jF_j)$, and $\bigcap_jF_j$ does not meet any of the sets $K_j$.
\end{proof}

\begin{theorem}\label{thm:nucleus}
Let $S\ne0$ be a trigonometric series with $S_N(x)\to0$ for almost every $x\in\T$, and let $N(S)=\{x\in\T:\sup_N|S_N(x)|=\infty\}$. Then $S\in\PF$, and for every $\eps>0$ there is $T\in\PF(N(S))$ with $\|T-S\|\le\eps$. In particular $\PF(N(S))\ne\{0\}$.
\end{theorem}

\begin{proof}
We have $S\in\PF$ by (F2). For $m\ge1$ the set $K_m=\{x:|S_N(x)|\le m\text{ for all }N\ge0\}$ is closed, and $N(S)=\T\setminus\bigcup_mK_m$. By Theorem~\ref{thm:C} with $F=K_m$, the sets $K_m$ satisfy the hypothesis of Lemma~\ref{lem:push}. This gives $T$. If $\eps<\|S\|$, then $T\ne0$.
\end{proof}

\begin{corollary}\label{cor:char}
For every set $P\subseteq\T$ the following are equivalent: \textup{(a)} $P$ is a set of uniqueness; \textup{(b)} every closed subset of $P$ is a set of uniqueness; \textup{(c)} $\PF(P)=\{0\}$.
\end{corollary}

\begin{proof}
Clearly (a) implies (b). Assume (b), and let $T\in\PF(F)$ with a closed set $F\subseteq P$. By (F4), $T_N(x)\to0$ for all $x\notin F$. Since $F$ is a set of uniqueness, $T=0$. So (c) holds.

Now suppose that (a) fails. Then there is a trigonometric series $S\ne0$ with $S_N(x)\to0$ for all $x\notin P$. Let $Q=\{x:S_N(x)\not\to0\}$. This is a Borel set, and $Q\subseteq P$. If $|Q|=0$, then Theorem~\ref{thm:nucleus} gives a series $T\ne0$ in $\PF(N(S))$, and $N(S)\subseteq Q\subseteq P$. If $|Q|>0$, then $Q$ contains a closed set $K$ of positive measure. Let $T$ be the Fourier series of the indicator function $\mathbf 1_K$. Then $T\in\PF$ by the Riemann--Lebesgue lemma, $T(0)=|K|/2\pi\ne0$, and $\pair fT=\frac1{2\pi}\int_Kf\,dx=0$ if $f=0$ on $K$. So $T\in\PF(K)$. In both cases $\PF(P)\ne\{0\}$, and (c) fails.
\end{proof}

Theorem~\ref{thm:A} is the implication from (b) to (a). Note that Theorem~\ref{thm:A} does not use determinacy.

\section{A game: proof of Theorem \ref{thm:D}}\label{sec:game}

\subsection{A lemma on trees}
\begin{lemma}\label{lem:tree}
Let $\Sigma$ be a set. For every $s\in\Sigma$ let a closed set $H(s)\subseteq\T$, a series $\val(s)\in\PF(H(s))$ and a set $\suc(s)\subseteq\Sigma$ be given, such that $H(t)\subseteq H(s)$ for all $t\in\suc(s)$, and such that $\val(s)$ lies in the closed linear span of $\{\val(t):t\in\suc(s)\}$. Then for every $s_0\in\Sigma$ and $\eps>0$ there are a closed set $F$ and $T\in\PF(F)$ with $\|T-\val(s_0)\|\le\eps$ such that for every $x\in F$ there is an infinite sequence $s_0,s_1,s_2,\dots$ with $s_{n+1}\in\suc(s_n)$ and $x\in H(s_n)$ for all $n\ge0$.
\end{lemma}

\begin{proof}
A path is a finite sequence $(s_0,s_1,\dots,s_n)$ with $s_{i+1}\in\suc(s_i)$ for all $i<n$. For a path $p$ let $p^*$ be its last element. We construct finite sets $\Lambda_n$ of paths, where every path in $\Lambda_n$ has $n+1$ entries, and numbers $c_p$, $p\in\Lambda_n$. Let $\Lambda_0=\{(s_0)\}$ and $c_{(s_0)}=1$. If $\Lambda_n$ is constructed, then for each $p\in\Lambda_n$ we approximate $\val(p^*)$ by a finite linear combination $\sum_tw_{p,t}\val(t)$ with $t\in\suc(p^*)$. Let $\Lambda_{n+1}$ consist of the paths $(p,t)$ that occur here, and let $c_{(p,t)}=c_pw_{p,t}$. If the approximations are good enough, the series $T_n=\sum_{p\in\Lambda_n}c_p\val(p^*)$ satisfy $\|T_{n+1}-T_n\|\le\eps2^{-n-1}$. So they converge to some $T\in\PF$ with $\|T-\val(s_0)\|\le\eps$.

The sets $F_n=\bigcup_{p\in\Lambda_n}H(p^*)$ are closed and decreasing, and $T_n\in\PF(F_n)$. By (S4), $T\in\PF(F)$ with $F=\bigcap_nF_n$. Let $x\in F$. The paths $p\in\bigcup_n\Lambda_n$ with $x\in H(p^*)$ form a tree: if $(p,t)$ is one of them, then $p$ is one, too, because $H(t)\subseteq H(p^*)$. This tree has at least one and at most finitely many elements in each $\Lambda_n$. By K\H onig's lemma it has an infinite branch.
\end{proof}

\subsection{The game}
Let $P\subseteq\T$ be closed, let $S\in\PF(P)$, $S\ne0$, and let $E\subseteq\T$. In the game $\mathcal G(S,P,E)$ the players I and II choose alternately
\[
\begin{array}{c|ccccccc}
\text{I}&f_0&&f_1&&f_2&&\cdots\\
\text{II}&&(T_1,D_1)&&(T_2,D_2)&&\cdots
\end{array}
\]
We put $T_0=S$ and $D_0=P$. The rules for $k=0,1,2,\dots$ are:
\begin{facts}
\item[(R1)] $f_k\in A$ and $\pair{f_k}{T_k}\ne0$;
\item[(R2)] $D_{k+1}\subseteq D_k$ is closed, $\diam D_{k+1}\le2^{-k}$, $T_{k+1}\in\PF(D_{k+1})$ and $\pair{f_k}{T_{k+1}}\ne0$.
\end{facts}
So all $T_k$ are different from $0$, and all $D_k$ are nonempty. In an infinite run the intersection of the sets $D_k$ is one point, the \emph{outcome} of the run. Player~I wins the run if the outcome lies in $E$, and otherwise player~II wins. We call $D_k$ the current set of a position in which $D_k$ is the last set that was chosen; at the beginning it is $D_0=P$. The rules do not require any relation between $T_{k+1}$ and $T_k$. This will be important.

\begin{lemma}\label{lem:det}
Every position that is reached according to the rules can be continued. If $E$ is a Borel set, then one of the players has a winning strategy in $\mathcal G(S,P,E)$.
\end{lemma}

\begin{proof}
Player I can move because $T_k\ne0$. Suppose that it is the turn of player~II, after the move $f_k$. Then $\pair{f_k}{T_k}\ne0$, so $f_k\cdot T_k\ne0$, and by (S5) there are a closed set $K$ with $\diam K\le2^{-k}$ and $\phi\in A$ that vanishes outside $K$ with $\pair\phi{f_k\cdot T_k}\ne0$. Then $(\phi\cdot T_k,D_k\cap K)$ is a legal move, by (S2) and because $\pair{f_k}{\phi\cdot T_k}=\pair\phi{f_k\cdot T_k}\ne0$.

So the positions form a nonempty pruned tree on the set of all possible moves. The outcome is a continuous function on the space of the infinite runs, because the outcome of every run that begins with $f_0,(T_1,D_1),\dots,f_{k-1},(T_k,D_k)$ lies in $D_k$, and $\diam D_k\to0$. So if $E$ is a Borel set, then the set of the runs that player~I wins is a Borel set, and (F6) applies.
\end{proof}

\begin{proposition}\label{prop:II}
If player~II has a winning strategy in $\mathcal G(S,P,E)$, then for every $\eps>0$ there is $T\in\PF(P\setminus E)$ with $\|T-S\|\le\eps$.
\end{proposition}

\begin{proof}
Let $\tau$ be a winning strategy of player~II. Let $\Sigma$ be the set of all positions $s$ in which it is the turn of player~I and in which player~II has followed $\tau$. Let $(\val(s),H(s))$ be the last move of player~II in $s$, and $(S,P)$ if no move has been made. If $f$ is a legal move of player~I in $s$, let $sf$ be the position that arises when player~I plays $f$ and player~II answers according to $\tau$. Let $\suc(s)$ be the set of all these positions $sf$.

\emph{$\val(s)$ lies in the closed linear span of the series $\val(sg)$, where $g$ runs through the legal moves in $s$.} Otherwise there is by (F1) a function $f\in A$ with $\pair f{\val(s)}\ne0$ and $\pair f{\val(sg)}=0$ for all legal moves $g$. The first property says that $f$ is itself a legal move in $s$. But then $\pair f{\val(sf)}\ne0$ by (R2), a contradiction.

So we can apply Lemma~\ref{lem:tree} to the position in which no move has been made. We get a closed set $F$ and $T\in\PF(F)$ with $\|T-S\|\le\eps$. For every $x\in F$ there is an infinite run in which player~II follows $\tau$ and in which $x$ lies in all the sets $D_k$. So $x$ is the outcome of this run. Since $\tau$ is a winning strategy, $x\notin E$; and $x\in D_0=P$. So $F\subseteq P\setminus E$.
\end{proof}

\begin{proposition}\label{prop:Inot}
If $\PF(E)=\{0\}$, then player~I has no winning strategy in $\mathcal G(S,P,E)$.
\end{proposition}

\begin{proof}
Suppose that $\sigma$ is a winning strategy of player~I, and let $f$ be its first move. By (R1), $\pair fS\ne0$, so $f\cdot S\ne0$. The strategy $\sigma$ has an answer to every legal move of player~II. We use moves of the form $(h\cdot S,H)$ with $h\in A$, and we apply Lemma~\ref{lem:tree} to the following set $\Sigma$. Its elements are the triples $(s,g,H)$, where $s$ is a position in which it is the turn of player~II and in which player~I has followed $\sigma$, $g\in A$, and $H$ is a closed subset of the current set of $s$ with $g\cdot S\in\PF(H)$. The closed set that Lemma~\ref{lem:tree} assigns to such a triple is its third component $H$. Let
\[\val(s,g,H)=(gb)\cdot S,\qquad\text{where $b$ is the last move of player~I in $s$.}\]
This series lies in $\PF(H)$ by (S1). We begin with the triple $t_0=((f),1,P)$, for which $\val(t_0)=f\cdot S$.

\emph{Successors.} Let $(s,g,H)\in\Sigma$, and let $b=f_k$ be the last move of player~I in $s$. Let $a,\phi\in A$, and let $K$ be a closed set with $\diam K\le2^{-k}$ outside which $\phi$ vanishes. We consider the move
\begin{equation}\label{eq:move}
\bigl((\phi ga)\cdot S,\;H\cap K\bigr)
\end{equation}
of player~II in $s$. By (S1) and (S2), $(\phi ga)\cdot S\in\PF(H\cap K)$. So the move is legal if and only if $\pair b{(\phi ga)\cdot S}\ne0$. For all $a,\phi,K$ for which it is legal, let $b'$ be the answer of $\sigma$, let $s'$ be the position after \eqref{eq:move} and $b'$, and let $(s',\phi g,H\cap K)$ be an element of $\suc(s,g,H)$. This triple belongs to $\Sigma$, since $H\cap K$ is the current set of $s'$ and $(\phi g)\cdot S\in\PF(H\cap K)$. Its value is $(\phi gb')\cdot S$.

\emph{The span condition.} Suppose that $\val(s,g,H)=(gb)\cdot S$ does not lie in the closed linear span of the values of the successors. By (F1) there is $a\in A$ with
\[\pair a{(gb)\cdot S}\ne0\qquad\text{and}\qquad\pair a{(\phi gb')\cdot S}=0\quad\text{for all successors.}\]
By the first property $(agb)\cdot S\ne0$. So by (S5) there are a closed set $K$ with $\diam K\le2^{-k}$ and $\phi\in A$ that vanishes outside $K$ with $\pair\phi{(agb)\cdot S}\ne0$. For these $a,\phi,K$ the move \eqref{eq:move} is legal, because $\pair b{(\phi ga)\cdot S}=\pair\phi{(agb)\cdot S}\ne0$. The answer $b'$ of $\sigma$ satisfies (R1), that is, $\pair{b'}{(\phi ga)\cdot S}\ne0$. But
\[\pair{b'}{(\phi ga)\cdot S}=\pair a{(\phi gb')\cdot S},\]
and this is $0$ by the choice of $a$, a contradiction.

\emph{Conclusion.} Let $\eps>0$. By Lemma~\ref{lem:tree} there are a closed set $F$ and $T\in\PF(F)$ with $\|T-f\cdot S\|\le\eps$ such that for every $x\in F$ there is an infinite run in which player~I follows $\sigma$ and in which $x$ lies in all the sets $D_k$. So $x$ is the outcome of this run, and $x\in E$, because $\sigma$ is a winning strategy. Hence $F\subseteq E$, so $T\in\PF(E)=\{0\}$, and $\|f\cdot S\|\le\eps$. As $\eps$ was arbitrary, $f\cdot S=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
If $S=0$, let $T=0$. Let $S\ne0$. By Corollary~\ref{cor:char}, a closed set $F$ with $\PF(F)\ne\{0\}$ is a set of multiplicity. So the hypothesis on $E$ gives $\PF(E)=\{0\}$. By Proposition~\ref{prop:Inot} player~I has no winning strategy in $\mathcal G(S,P,E)$. By Lemma~\ref{lem:det} player~II has one, and Proposition~\ref{prop:II} gives $T$.
\end{proof}

\begin{remark}\label{rem:borel}
That $E$ is a Borel set is used only for the determinacy of the game. Let $E$ be a set such that neither $E$ nor $\T\setminus E$ contains an uncountable closed set, and let $S\in\PF$, $S\ne0$. Then $\PF(E)=\PF(\T\setminus E)=\{0\}$, because countable sets are sets of uniqueness. By Propositions~\ref{prop:Inot} and \ref{prop:II} neither player has a winning strategy in $\mathcal G(S,\T,E)$.
\end{remark}

\section{The Union Problem: proof of Theorem \ref{thm:B}}\label{sec:union}

\begin{corollary}\label{cor:many}
Let $E_1,E_2,\dots\subseteq\T$ be Borel sets with $\PF(E_n)=\{0\}$ for all $n$, let $P\subseteq\T$ be closed, $S\in\PF(P)$ and $\eps>0$. Then there is $T\in\PF(P\setminus\bigcup_nE_n)$ with $\|T-S\|\le\eps$.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:char} no $E_n$ contains a closed set of multiplicity. Let $T_0=S$ and $P_0=P$. By Theorem~\ref{thm:D} we can choose successively closed sets $P_n\subseteq P_{n-1}\setminus E_n$ and series $T_n\in\PF(P_n)$ with $\|T_n-T_{n-1}\|\le\eps2^{-n}$. The limit $T$ of the sequence $T_n$ satisfies $\|T-S\|\le\eps$, and by (S4) it is supported by $\bigcap_nP_n\subseteq P\setminus\bigcup_nE_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $E_1,E_2,\dots$ be Borel sets of uniqueness, let $E'$ be an arbitrary set of uniqueness, and suppose that $E=E'\cup\bigcup_nE_n$ is not a set of uniqueness. By Corollary~\ref{cor:char} there are a closed set $P\subseteq E$ and $R\in\PF(P)$ with $R\ne0$, and we have $\PF(E_n)=\{0\}$ for all $n$ and $\PF(E')=\{0\}$. Corollary~\ref{cor:many} with $\eps<\|R\|$ gives $T\ne0$ in $\PF(P\setminus\bigcup_nE_n)$. But $P\setminus\bigcup_nE_n\subseteq E'$, so $T\in\PF(E')=\{0\}$, a contradiction. The first statement of the theorem is the case $E'=\emptyset$; the empty set is a set of uniqueness by Cantor's theorem.
\end{proof}

\section{Other problems from the list of Kechris and Louveau}\label{sec:cons}

A set is \emph{of interior uniqueness} if all its closed subsets are sets of uniqueness. A nonempty closed set $E$ is an $M^p$\emph{-set} if the closure of $E\cap V$ is a set of multiplicity for every open set $V$ that meets $E$. The theorems above answer six problems of the list in \cite[pp.~349--351]{KL}; see Table~\ref{tab:problems}.

Problems 1 and 3 are Theorems~\ref{thm:B} and \ref{thm:A}. By Theorem~\ref{thm:A}, interior uniqueness is the same as uniqueness, so Problem~2 is the same as Problem~1. Problem~17 follows from Theorem~\ref{thm:nucleus} and Corollary~\ref{cor:char}. For Problems 4 and 5, let $E_0$ be a closed set of multiplicity. By a theorem of Kaufman \cite[VII.3.9]{KL} there is an $M^p$-set $E\subseteq E_0$ that is a Helson set, and Debs and Saint Raymond (\cite{DSR}, see \cite[VII.4.1, and the proof of VII.4.2]{KL}) constructed a $G_\delta$ set $G\subseteq E$ that is dense in $E$ and of interior uniqueness. By Theorem~\ref{thm:A}, $G$ is a set of uniqueness. This answers Problem~5. By Baire's theorem a dense $G_\delta$ subset of the closed set $E$ is not of the first category in $E$. This answers Problem~4. Moreover, $G$ cannot be covered by countably many closed sets of uniqueness \cite[VII.4.2]{KL}. So there is a $G_\delta$ set of uniqueness with this property, which answers a question in \cite[p.~262]{KL}. Our search for earlier answers to Problems 4, 5 and 17 and to this question was limited; in particular we could not consult \cite{KL2}.

\begin{table}[t]\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.09\linewidth}>{\raggedright\arraybackslash}p{0.62\linewidth}>{\raggedright\arraybackslash}p{0.21\linewidth}@{}}
\toprule
Problem&Question&Answer\\\midrule
1&(Union Problem) Is the union of two or countably many Borel sets of uniqueness a set of uniqueness?&Yes\\
2&Is the union of two or countably many Borel sets of interior uniqueness a set of interior uniqueness?&Yes\\
3&(Interior Problem) Is every $(G_{\delta\sigma})$ set of interior uniqueness a set of uniqueness?&Yes, for all sets\\
4&Is every $G_\delta$ set of uniqueness of the first category in every $M^p$-set that contains it?&No\\
5&Is the $G_\delta$ set constructed by Debs and Saint Raymond in \cite[VII.4.1]{KL} a set of uniqueness or of multiplicity?&A set of uniqueness\\
17&If $S\ne0$ converges to $0$ almost everywhere, is the set $\{x:\sup_N|S_N(x)|=\infty\}$ a set of multiplicity?&Yes; it even contains a closed one\\\bottomrule
\end{tabular}
\caption{Answers to problems of the list in \cite[pp.~349--351]{KL}. Here $S$ is a trigonometric series.}\label{tab:problems}
\end{table}

\begin{remark}[co-analytic and analytic sets]
The first statement of Theorem~\ref{thm:B} holds for co-analytic sets $E_n$. For otherwise there is by Corollary~\ref{cor:char} a closed set $P\subseteq\bigcup_nE_n$ with $\PF(P)\ne\{0\}$. The analytic sets $P\setminus E_n$ have an empty intersection. By Novikov's separation theorem \cite[28.5]{Ke} there are Borel sets $B_n\supseteq P\setminus E_n$ with $\bigcap_nB_n=\emptyset$. The Borel sets $P\setminus B_n\subseteq E_n$ are sets of uniqueness, and their union is $P$. This contradicts Theorem~\ref{thm:B}.

The Union Problem is sometimes stated for analytic sets, too \cite[p.~66]{Kh2}. We do not know whether Theorem~\ref{thm:B} can be proved in ZFC for two analytic sets. By Theorem~\ref{thm:A} and \cite[p.~239]{KL} this would follow from a positive answer to Problem~7 of the list, whether the $\sigma$-ideal of closed sets of uniqueness is strongly calibrated. If there is a measurable cardinal, then it holds for countably many analytic sets: by a theorem of Martin \cite{Ma1}, whose proof covers all games in which the number of possible moves is smaller than the measurable cardinal, the game $\mathcal G(S,P,E)$ is then determined for analytic $E$, and nothing else in the proof has to be changed.
\end{remark}

\section{How the proofs were found and checked}\label{sec:prov}

\paragraph{Origin.} The proofs were found on 27 and 28 December 2026 by sessions of Claude, an AI system made by Anthropic, that worked on the two problems under the direction of Peter Burton. The proof of Theorem~\ref{thm:C} that is given here is due to a session of Claude Opus 5.6; the function $P$ in Lemma~\ref{lem:mult} was found by a session that had been given only the statements. Before this, longer proofs of Theorem~\ref{thm:C} or of special cases of it had been found by the same session and by others. The game, and the idea to multiply the moves of the first player by functions, come from a session that worked on the Union Problem; the form of Theorem~\ref{thm:D} and the additional set $E'$ in Theorem~\ref{thm:B} come from another one. The sessions were not completely independent, because some of them had seen parts of the work of others. This note was written by Claude Opus 5.6. It follows a plan for a formal proof that was made from the reports of these sessions.

\paragraph{Checks.} Further sessions of Claude were given the proofs, or only the statements, and were asked to find errors. They found no gap in the proofs that are used here. In a test of this procedure two sessions received copies of the proof of Theorem~\ref{thm:A} in each of which three errors had been planted, and each of them found all three. Finally a session received the present note without this section. It derived every step again and found no mathematical error; its remarks on the wording have been taken into account. But all these sessions belong to the same family of AI models as the sessions that found the proofs, so they may share their blind spots. No human has fully checked the proofs. For Theorems~\ref{thm:A} and \ref{thm:B} there is also the formal proof that is described next; its correctness does not rest on the judgment of these sessions.

\paragraph{Formal proof.} Theorems~\ref{thm:A} and \ref{thm:B} have been proved in Lean~4 with Mathlib, along the lines of this note. The formal statements are those of the introduction. Table~\ref{tab:lean} gives the names of the main steps. Theorem~\ref{thm:nucleus} is not stated separately in Lean; its argument is part of the proof of \texttt{exists\_suppIn\_of\_tendsto}. The remarks and Section~\ref{sec:cons} are not formalized. For them there are only the checks described above, and they should be regarded as claims until a specialist has read them.
\begin{table}[t]\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
In this note&In Lean\\\midrule
Theorem~\ref{thm:A}&\texttt{isSetOfUniqueness\_of\_forall\_isClosed\_subset}\\
Theorem~\ref{thm:B}&\texttt{isSetOfUniqueness\_iUnion\_of\_borel},\\
&\texttt{isSetOfUniqueness\_union\_iUnion\_of\_borel}\\
Theorem~\ref{thm:C}&\texttt{removable}\\
Theorem~\ref{thm:D}, Corollary~\ref{cor:many}&\texttt{dense\_split}, \texttt{dense\_split\_iUnion}\\
Lemmas~\ref{lem:mult} and \ref{lem:abel}&\texttt{multiplier}, \texttt{abel\_symm}, \texttt{abel\_shift}\\
Propositions~\ref{prop:window} and \ref{prop:K}&\texttt{window\_estimate}, \texttt{key\_estimate}\\
Lemma~\ref{lem:push}, Corollary~\ref{cor:char}&\texttt{push\_off}, \texttt{exists\_suppIn\_of\_tendsto}\\
Lemma~\ref{lem:tree}&\texttt{tree\_lemma}\\
Propositions~\ref{prop:II} and \ref{prop:Inot}&\texttt{exists\_of\_two\_wins}, \texttt{not\_one\_wins}\\
(F6)&\texttt{borel\_determinacy\_interface}\\\bottomrule
\end{tabular}
\caption{Names of the main steps in the formal proof.}\label{tab:lean}
\end{table}

The development has been public on GitHub since 28 December 2026. It appeared there before this note and is the first presentation of Theorems~\ref{thm:A} and \ref{thm:B}:
\begin{center}
\url{https://github.com/peterburton1728/sets-of-uniqueness}\\
commit \texttt{762cddb5aaeb65099762cb79339ad09fcd1a2565}
\end{center}
It was written on 28 December 2026 by sessions of Claude Opus 5.6, and it builds with Lean 4.37.1 and Mathlib v4.37.1. Both theorems use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The complete proofs are accepted by Lean's own kernel and by the independent checkers con-ron, con-leche and NanoDa. Borel determinacy is taken from the formalization of S.~Manthe \cite{Mn}. It was adapted to these versions and is compiled again as part of the package, but it is not credited to this work; Theorem~\ref{thm:A} does not use it. A reader who trusts Lean and Mathlib needs to check only that the formal statements say what they should. For Theorem~\ref{thm:A} and the first statement of Theorem~\ref{thm:B} they are in the files \texttt{InteriorChallenge.lean} and \texttt{UnionChallenge.lean}, which import only Mathlib and have about 50 lines each.

\end{document}